\documentclass[11pt]{amsart}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[a4paper,margin=1in]{geometry}
\usepackage[colorlinks=true,allcolors=blue]{hyperref}

\newcommand{\AuthorName}{\c{C}a\u{g}da\c{s} Uzuno\u{g}lu}
\newcommand{\AuthorAddress}{Istanbul, T\"urkiye}
\newcommand{\AuthorEmail}{cagdasuzunoglu@gmail.com}
\newcommand{\AuthorBackground}{The author is not a professional mathematician and works as a civil engineer.}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}

\newcommand{\poch}[2]{(#1)_{#2}}
\newcommand{\half}{\tfrac12}

\title[A WZ proof of a conjecture of Sun on a series for $3\zeta(3)$]{A WZ proof of a conjecture of Z.-W.\ Sun\\ on a series for $3\zeta(3)$}
\author{\AuthorName}
\address{\AuthorAddress}
\email{\AuthorEmail}
\urladdr{https://orcid.org/0009-0003-8467-3658}
\date{30 November 2026}

\begin{document}

\begin{abstract}
We prove the identity
\[
\sum_{k=1}^{\infty}\frac{(21k-8)\bigl(2H_{3k-1}-H_{k-1}\bigr)-\dfrac{4(27k-11)}{3(3k-1)}}{k^{3}\binom{2k}{k}^{3}}=3\zeta(3),
\]
conjectured by Z.-W.\ Sun in January 2026. The proof is a one-parameter deformation of Zeilberger's series
$\sum_{k\ge1}(21k-8)/(k^{3}\binom{2k}{k}^{3})=\zeta(2)$ by a Wilf--Zeilberger pair, which is an instance of a
WZ seed of K.~C.~Au descending from Dougall's ${}_5F_4$ summation; Sun's identity is the derivative of the
deformed identity at the base point. All estimates are given with explicit constants. The proof was found and
checked with the help of AI systems and has not yet been examined by a human expert; Section~\ref{sec:ai} describes exactly how
it was obtained.
\end{abstract}

\maketitle

\section{Introduction}

Let $H_0=0$, $H_m=\sum_{r=1}^{m}1/r$, and $w_k=1/\bigl(k^{3}\binom{2k}{k}^{3}\bigr)$. Zeilberger \cite{Zeil}
proved by the WZ method \cite{WZ} that
\begin{equation}\label{eq:zeil}
\sum_{k=1}^{\infty}(21k-8)\,w_k=\zeta(2).
\end{equation}
A harmonic-number companion, obtained by K.~C.~Au (see \cite[Remark~1.7]{HouSun}), is
$\sum_{k\ge1}\bigl((21k-8)(H_{2k-1}-H_{k-1})-\tfrac72\bigr)w_k=\zeta(3)$, and Hou and Sun \cite{HouSun}
evaluated higher derivatives of the same kernel. Motivated by \eqref{eq:zeil}, Sun conjectured the following
(\cite[Conjecture~3.8, eq.~(3.12)]{Sun}; also Question~507600 on MathOverflow \cite{SunMO}).

\begin{theorem}\label{thm:main}
We have
\begin{equation}\label{eq:main}
\sum_{k=1}^{\infty}w_k\left[(21k-8)\bigl(2H_{3k-1}-H_{k-1}\bigr)-\frac{4(27k-11)}{3(3k-1)}\right]=3\zeta(3).
\end{equation}
\end{theorem}

The harmonic number $H_{3k-1}$ does not arise from differentiating the kernel
$\Gamma(x)^{6}/\Gamma(2x)^{3}$ of \eqref{eq:zeil} in $x$. It arises instead from a different deformation:
we exhibit a WZ pair $(F,G)$ depending on a real parameter $t$ such that
\begin{equation}\label{eq:param}
\sum_{n\ge0}G(n,0;t)=\frac12\sum_{j\ge0}\left[\frac{1}{u_j(u_j-t)}-\frac{1}{v_j(v_j-t)}\right],
\qquad u_j=j+\half,\ v_j=j+1,
\end{equation}
for $|t|\le\frac18$. At $t=0$ this is \eqref{eq:zeil}, and its $t$-derivative at $t=0$ is \eqref{eq:main}.
The pair is an instance of Au's WZ seed \textsf{Seed3} \cite{AuJSC,AuHarm}; see Section~\ref{sec:origin}.

As far as we could determine on 30 November 2026 (see Section~\ref{sec:ai}), no proof of \eqref{eq:main} had
appeared.

\subsection*{Notation}
$\poch{x}{m}=x(x+1)\cdots(x+m-1)$ for integers $m\ge0$, $\poch{x}{0}=1$. Throughout, $n,j$ are integers $\ge0$,
$t$ is real with $|t|\le\frac18$, $k=n+1$, $u=u_j=j+\half$, $v=v_j=j+1$. We use repeatedly that
\begin{equation}\label{eq:basic}
1-t\ge\tfrac78,\quad 1+t\ge\tfrac78,\quad \half-t\ge\tfrac38,\quad 1-2t\ge\tfrac34,\quad 3-2t\ge\tfrac{11}{4}.
\end{equation}

\section{The WZ pair}

Define
\begin{align*}
L(n,j;t)&=\frac{\poch{1-t}{n}\,\poch{1+t}{n}\,\poch{1}{n}\,\poch{2}{3n}\,\poch{1-t}{n+j}\,\poch{1}{n+2j}\,\poch{\half-t}{j}}
{4^{n}(1-2t)(1-t)\,\poch{\tfrac32}{n+j}\,\poch{1}{2n}\,\poch{3-2t}{3n+2j}\,\poch{2}{2n+j}},\\[4pt]
f(n,j;t)&=2n+2j+\tfrac32-t,\\[2pt]
P(n,j;t)&=\frac{(n+j+1-t)(n+2j+1)}{(2n+1)(3n+2j+3-2t)},\\[4pt]
Q(n,j;t)&=j+\half-t-\frac{(n+1-t)(3n+2)}{8(2n+j+2)},\\[2pt]
B&=f+PQ,\qquad F=Lf,\qquad G=LB.
\end{align*}
By \eqref{eq:basic} every factor of every Pochhammer symbol in $L$ is positive, so $L>0$, and all denominators
of $P$ and $Q$ are positive. Thus $F$ and $G$ are well defined and smooth in $t$ for all $n,j\ge0$,
$|t|\le\frac18$. We usually suppress $t$.

\section{Shift quotients and the WZ equation}

\begin{lemma}\label{lem:shift}
We have
\begin{align}
r_n:=\frac{L(n+1,j)}{L(n,j)}&=\frac{(n+1-t)(n+1+t)(n+1)\,\poch{3n+2}{3}\,(n+j+1-t)(n+2j+1)}
{4(n+j+\tfrac32)\,\poch{2n+1}{2}\,\poch{3n+2j+3-2t}{3}\,\poch{2n+j+2}{2}},\label{eq:rn}\\[4pt]
r_j:=\frac{L(n,j+1)}{L(n,j)}&=\frac{(n+j+1-t)(n+2j+1)(n+2j+2)(j+\half-t)}
{(n+j+\tfrac32)(3n+2j+3-2t)(3n+2j+4-2t)(2n+j+2)}.\label{eq:rj}
\end{align}
\end{lemma}

\begin{proof}
Use $\poch{x}{m+1}=\poch{x}{m}(x+m)$ factor by factor. Under $n\to n+1$ the numerator gains $(n+1-t)$,
$(n+1+t)$, $(n+1)$, $(3n+2)(3n+3)(3n+4)$, $(n+j+1-t)$, $(n+2j+1)$, and the denominator gains $4$,
$(n+j+\tfrac32)$, $(2n+1)(2n+2)$, $\poch{3n+2j+3-2t}{3}$, $(2n+j+2)(2n+j+3)$. Under $j\to j+1$ the numerator
gains $(n+j+1-t)$, $(n+2j+1)(n+2j+2)$, $(j+\half-t)$, and the denominator gains $(n+j+\tfrac32)$,
$(3n+2j+3-2t)(3n+2j+4-2t)$, $(2n+j+2)$.
\end{proof}

\begin{lemma}[WZ equation]\label{lem:wz}
As an identity of rational functions in three indeterminates $n,j,t$,
\begin{equation}\label{eq:wzrat}
r_n\,f(n+1,j)-f(n,j)=r_j\,B(n,j+1)-B(n,j).
\end{equation}
Consequently, for all integers $n,j\ge0$ and $|t|\le\frac18$,
\begin{equation}\label{eq:wz}
F(n+1,j)-F(n,j)=G(n,j+1)-G(n,j).
\end{equation}
\end{lemma}

\begin{proof}
Identity \eqref{eq:wzrat} is a finite computation: substitute \eqref{eq:rn}, \eqref{eq:rj} and the definitions
of $f$ and $B$, bring everything over the common denominator
\[
8(n+j+\tfrac32)(2n+1)(2n+2)\,\poch{3n+2j+3-2t}{3}\,(2n+j+2)(2n+j+3),
\]
and expand; the numerator is the zero polynomial. This is the only step of the paper that we did by machine;
any computer algebra system verifies it in one line, and a self-contained exact check in plain Python is
reproduced in Appendix~\ref{app:code}. Since this common denominator is positive in our range, \eqref{eq:wzrat}
holds at all integer points $n,j\ge0$, and multiplying by $L(n,j)>0$ gives \eqref{eq:wz}.
\end{proof}

\section{The boundary $n=0$}

\begin{lemma}\label{lem:lower}
\begin{equation}\label{eq:lower}
L(0,j;t)=\frac{1}{4uv(u-t)(v-t)},\qquad
F(0,j;t)=\frac12\left[\frac{1}{u(u-t)}-\frac{1}{v(v-t)}\right].
\end{equation}
\end{lemma}

\begin{proof}
Induction on $j$. For $j=0$, $L(0,0)=1/((1-2t)(1-t))$ and $4\cdot\half\cdot1\cdot(\half-t)(1-t)=(1-2t)(1-t)$.
For the step, \eqref{eq:rj} with $n=0$ gives
\[
r_j=\frac{(j+1-t)(2j+1)(2j+2)(j+\half-t)}{(j+\tfrac32)(2j+3-2t)(2j+4-2t)(j+2)}
=\frac{(j+\half)(j+1)(j+\half-t)(j+1-t)}{(j+\tfrac32)(j+2)(j+\tfrac32-t)(j+2-t)},
\]
which is the quotient of the claimed values at $j+1$ and $j$. Finally $f(0,j)=u+v-t$ and $v-u=\half$, so
\[
\frac12\left[\frac{1}{u(u-t)}-\frac{1}{v(v-t)}\right]=\frac{(v-u)(v+u-t)}{2uv(u-t)(v-t)}=\frac{u+v-t}{4uv(u-t)(v-t)}.\qedhere
\]
\end{proof}

\section{Estimates}

\begin{lemma}\label{lem:rn}
$0<r_n\le\dfrac{(n+1)^{2}}{4(2n+1)(2n+3)}\le\dfrac1{12}$.
\end{lemma}

\begin{proof}
Positivity follows from \eqref{eq:basic}. In \eqref{eq:rn} we have: (a) $(n+1-t)(n+1+t)\le(n+1)^{2}$;
(b) $3n+2+i\le3n+2j+3+i-2t$ for $i=0,1,2$, because $2j+1-2t\ge\tfrac34$; (c) $n+j+1-t\le n+j+\tfrac32$;
(d) $n+2j+1\le2(2n+j+2)$; (e) $2n+j+3\ge2n+3$. Hence
\[
r_n\le\frac{2(n+1)^{3}}{4(2n+1)(2n+2)(2n+3)}=\frac{(n+1)^{2}}{4(2n+1)(2n+3)},
\]
and $3(n+1)^{2}\le(2n+1)(2n+3)$ is equivalent to $0\le n^{2}+2n$.
\end{proof}

\begin{lemma}\label{lem:L}
$0<L(n,j;t)\le\dfrac{32}{21}\,12^{-n}(j+1)^{-4}$.
\end{lemma}

\begin{proof}
By Lemma~\ref{lem:rn}, $L(n,j)\le12^{-n}L(0,j)$. In \eqref{eq:lower}, $u\ge\half(j+1)$, $v=j+1$,
$u-t\ge\tfrac38(j+1)$, $v-t\ge\tfrac78(j+1)$, so $4uv(u-t)(v-t)\ge\tfrac{21}{32}(j+1)^{4}$.
\end{proof}

\begin{lemma}\label{lem:B}
Let $s=n+j+2$. Then $0<f\le2(n+j+1)$, $0<P\le s$, $|Q|\le s$ and $|B|\le2s^{2}$.
\end{lemma}

\begin{proof}
$f\le2n+2j+\tfrac{13}{8}$. Since $n+2j+1\le3n+2j+3-2t$, we get $P\le(n+j+1-t)/(2n+1)\le n+j+\tfrac98$.
Write $Q=X-Y$ with $X=j+\half-t\in(0,j+\tfrac58]$ and
$Y=(n+1-t)(3n+2)/(8(2n+j+2))\in[0,\tfrac{3}{16}(n+\tfrac98)]$ (use $(3n+2)/(2n+2)<\tfrac32$); then
$|Q|\le\max(X,Y)\le s$. Finally $|B|\le f+P|Q|\le2s+s^{2}\le2s^{2}$ because $s\ge2$.
\end{proof}

\begin{corollary}\label{cor:FG}
Using $n+j+1\le(n+1)(j+1)$ and $n+j+2\le(n+2)(j+1)$,
\begin{equation}\label{eq:FG}
0<F(n,j;t)\le\frac{64}{21}\,\frac{n+1}{12^{n}(j+1)^{3}},\qquad
|G(n,j;t)|\le\frac{64}{21}\,\frac{(n+2)^{2}}{12^{n}(j+1)^{2}}.
\end{equation}
\end{corollary}

\section{Proof of the parametric identity \eqref{eq:param}}

Fix $t$ and sum \eqref{eq:wz} over $0\le n<N$, $0\le j<J$. Both sides telescope:
\begin{equation}\label{eq:tel}
\sum_{j<J}F(0,j)-\sum_{j<J}F(N,j)=\sum_{n<N}G(n,0)-\sum_{n<N}G(n,J).
\end{equation}
Let $J\to\infty$ with $N$ fixed. By \eqref{eq:FG} both $F$-series converge absolutely, and
$\bigl|\sum_{n<N}G(n,J)\bigr|\le\tfrac{64}{21}(J+1)^{-2}\sum_{n\ge0}(n+2)^{2}12^{-n}\to0$. Hence
\[
\sum_{j\ge0}F(0,j)-\sum_{j\ge0}F(N,j)=\sum_{n<N}G(n,0).
\]
Now let $N\to\infty$. By \eqref{eq:FG} and $\sum_{j\ge0}(j+1)^{-3}\le\tfrac32$,
$0<\sum_{j}F(N,j)\le\tfrac{32}{7}(N+1)12^{-N}\to0$. Therefore $\sum_{n}G(n,0)$ converges (absolutely, by
\eqref{eq:FG} with $j=0$) and equals $\sum_{j}F(0,j)$, which by Lemma~\ref{lem:lower} is the right side of
\eqref{eq:param}. \qed

\section{The column $j=0$}

Let $D_n=16(2n+1)/(3n+2)$ and
\[
M_n(t)=\frac{\poch{1-t}{n}^{2}\,\poch{1+t}{n}}{\poch{1}{n}^{3}}\cdot\frac{\poch{3}{3n}}{\poch{3-2t}{3n}}\cdot\frac{1}{(1-2t)(1-t)}.
\]

\begin{lemma}\label{lem:col}
$L(n,0;t)=w_k\,D_n\,M_n(t)$ with $k=n+1$, and $M_n(0)=1$.
\end{lemma}

\begin{proof}
Putting $j=0$ in $L$ and splitting off the $t$-dependent factors gives $L(n,0;t)=c_nM_n(t)$ with
\[
c_n=\frac{\poch{1}{n}^{5}\,\poch{2}{3n}}{4^{n}\,\poch{\tfrac32}{n}\,\poch{1}{2n}\,\poch{2}{2n}\,\poch{3}{3n}}.
\]
With $\poch{1}{n}=n!$, $\poch{2}{3n}=(3n+1)!$, $\poch{3}{3n}=(3n+2)!/2$, $\poch{1}{2n}=(2n)!$,
$\poch{2}{2n}=(2n+1)!$ and $\poch{\tfrac32}{n}=(2n+1)!/(4^{n}n!)$ we get
$c_n=2\,n!^{6}/\bigl((3n+2)(2n)!\,(2n+1)!^{2}\bigr)$. On the other hand $k!=(n+1)\,n!$ and
$(2k)!=2(n+1)(2n+1)!$ give $w_k=k!^{6}/(k^{3}(2k)!^{3})=n!^{6}/(8(2n+1)!^{3})$, hence $w_kD_n=c_n$.
\end{proof}

\begin{lemma}\label{lem:M}
$M_n'(0)=2H_{3k-1}-H_{k-1}$.
\end{lemma}

\begin{proof}
The logarithmic derivative is
\begin{equation}\label{eq:logder}
\frac{M_n'(t)}{M_n(t)}=-2\sum_{i=0}^{n-1}\frac{1}{1+i-t}+\sum_{i=0}^{n-1}\frac{1}{1+i+t}
+2\sum_{i=0}^{3n-1}\frac{1}{3+i-2t}+\frac{2}{1-2t}+\frac{1}{1-t}.
\end{equation}
At $t=0$ this equals $-2H_n+H_n+2(H_{3n+2}-\tfrac32)+2+1=2H_{3n+2}-H_n$.
\end{proof}

\begin{lemma}\label{lem:beta}
Let $\beta_n(t)=D_nB(n,0;t)$. Then
\[
\beta_n(0)=21k-8,\qquad\beta_n'(0)=-\frac{4(27k-11)}{3(3k-1)}.
\]
\end{lemma}

\begin{proof}
At $j=0$ we have $B=2n+\tfrac32-t+PQ$ with
\[
P(t)=\frac{(n+1)(n+1-t)}{(2n+1)(3n+3-2t)},\qquad Q(t)=\half-t-\frac{(3n+2)(n+1-t)}{16(n+1)},
\]
and
\begin{equation}\label{eq:PQder}
P'(t)=-\frac{(n+1)^{2}}{(2n+1)(3n+3-2t)^{2}},\qquad Q'(t)=-1+\frac{3n+2}{16(n+1)}.
\end{equation}
Thus $P(0)=\frac{n+1}{3(2n+1)}$, $Q(0)=\frac{3(2-n)}{16}$, $P'(0)=-\frac{1}{9(2n+1)}$,
$Q'(0)=-\frac{13n+14}{16(n+1)}$. Hence $B(n,0;0)=2n+\tfrac32+\frac{(n+1)(2-n)}{16(2n+1)}$ and
\[
D_nB(n,0;0)=\frac{(2n+1)(32n+24)+(n+1)(2-n)}{3n+2}=\frac{63n^{2}+81n+26}{3n+2}=21n+13=21k-8.
\]
Next
\[
\frac{\partial B}{\partial t}(n,0;0)=-1+P'(0)Q(0)+P(0)Q'(0)=-1-\frac{(2-n)+(13n+14)}{48(2n+1)}=-\frac{27n+16}{12(2n+1)},
\]
so $D_n\,\partial_tB(n,0;0)=-\dfrac{4(27n+16)}{3(3n+2)}=-\dfrac{4(27k-11)}{3(3k-1)}$.
\end{proof}

\begin{corollary}\label{cor:ak}
$G(n,0;t)=w_kM_n(t)\beta_n(t)$, hence $G(n,0;0)=(21k-8)w_k$ and
\begin{equation}\label{eq:ak}
\frac{\partial G}{\partial t}(n,0;0)=w_k\left[(21k-8)\bigl(2H_{3k-1}-H_{k-1}\bigr)-\frac{4(27k-11)}{3(3k-1)}\right],
\end{equation}
the $k$-th term of the series in \eqref{eq:main}.
\end{corollary}

\section{Differentiation term by term}

We use the standard theorem (\cite[Theorem~7.17]{Rudin} together with the Weierstrass $M$-test): if $g_m$ are
differentiable on $[-a,a]$, $\sum_mg_m(t)$ converges for every $t$, and
$\sum_m\sup_{|t|\le a}|g_m'(t)|<\infty$, then $g=\sum_mg_m$ is differentiable and $g'=\sum_mg_m'$. Here
$a=\frac18$.

\subsection*{Left side} Let $g_n(t)=G(n,0;t)=L(n,0;t)B(n,0;t)$. Then
$g_n'=L\cdot(\Lambda_nB+\partial_tB)$ where $\Lambda_n=\partial_t\log L(n,0;t)=M_n'/M_n$ is given by
\eqref{eq:logder}. For $|t|\le\frac18$ each term $1/(1+i\mp t)$ is at most $\frac87$ and each term
$1/(3+i-2t)$ is at most $\frac4{11}$, so
\[
|\Lambda_n(t)|\le3n\cdot\tfrac87+6n\cdot\tfrac4{11}+\tfrac83+\tfrac87\le6(n+1).
\]
By Lemma~\ref{lem:B}, $|B(n,0;t)|\le2(n+2)^{2}$. In \eqref{eq:PQder}, $3n+3-2t\ge\tfrac{11}{4}(n+1)$ and
$n+1-t\le\tfrac98(2n+1)$ give $|P'|\le\tfrac{16}{121}<\tfrac17$ and $0<P\le\tfrac9{22}<\half$; moreover
$(3n+2)/(16(n+1))\in[\tfrac18,\tfrac3{16})$ gives $|Q'|\le1$, and $|Q|\le n+1$ as in the proof of
Lemma~\ref{lem:B}. Hence
\[
\Bigl|\frac{\partial B}{\partial t}(n,0;t)\Bigr|=|-1+P'Q+PQ'|\le1+\frac{n+1}{7}+\frac12\le n+2.
\]
With $L(n,0;t)\le\tfrac{32}{21}12^{-n}$ (Lemma~\ref{lem:L}) we obtain
\begin{equation}\label{eq:majL}
\sup_{|t|\le1/8}|g_n'(t)|\le\frac{32}{21}\,12^{-n}\bigl[12(n+1)(n+2)^{2}+(n+2)\bigr]\le\frac{32}{21}\cdot13\,(n+2)^{3}\,12^{-n},
\end{equation}
which is summable.

\subsection*{Right side} Let $\varphi_j(t)=F(0,j;t)$, so that
$\varphi_j'(t)=\frac12\bigl[u^{-1}(u-t)^{-2}-v^{-1}(v-t)^{-2}\bigr]$. With $u\ge\half(j+1)$,
$u-t\ge\tfrac38(j+1)$, $v-t\ge\tfrac78(j+1)$,
\begin{equation}\label{eq:majR}
\sup_{|t|\le1/8}|\varphi_j'(t)|\le\frac12\Bigl(\frac{128}{9}+\frac{64}{49}\Bigr)(j+1)^{-3}\le8\,(j+1)^{-3},
\end{equation}
which is summable.

\medskip
Therefore both sides of \eqref{eq:param} are differentiable on $(-\frac18,\frac18)$ with term-by-term
derivatives. As the two sides agree on the whole interval, their derivatives at $t=0$ agree:
\begin{equation}\label{eq:der}
\sum_{n\ge0}\frac{\partial G}{\partial t}(n,0;0)=\sum_{j\ge0}\varphi_j'(0).
\end{equation}

\section{Proof of Theorem \ref{thm:main}}

By Corollary~\ref{cor:ak} the left side of \eqref{eq:der} is the series in \eqref{eq:main}. The right side is
\[
\frac12\sum_{j\ge0}\Bigl[(j+\half)^{-3}-(j+1)^{-3}\Bigr]
=\frac12\Bigl[8\sum_{m\ \mathrm{odd}}m^{-3}-\zeta(3)\Bigr]
=\frac12\Bigl[8\bigl(1-2^{-3}\bigr)-1\Bigr]\zeta(3)=3\zeta(3).\qed
\]

\begin{remark}
At $t=0$, \eqref{eq:param} and Corollary~\ref{cor:ak} give
$\sum_k(21k-8)w_k=\frac12\sum_j[u^{-2}-v^{-2}]=\frac12[4(1-2^{-2})-1]\zeta(2)=\zeta(2)$, which is
\eqref{eq:zeil}. Numerically, both sides of \eqref{eq:param} agree to more than $100$ digits at
$t=0,\pm\frac18,\frac{7}{101},-\frac{12}{101},\frac{3}{40}$, and the two sides of
\eqref{eq:main} agree to more than $100$ digits.
\end{remark}

\section{Origin of the pair}\label{sec:origin}

Au's list of WZ seeds \cite[\S2]{AuHarm} (reproduced there from \cite{AuJSC}) contains
\[
\textsf{Seed3}(a,b,d,k)=\frac{2^{2d}(a+2k)\,\Gamma(a-b+\half)\Gamma(a+k)\Gamma(b+2k)\Gamma(d+k)\Gamma(2a-b-2d+1)}
{\Gamma(b)\Gamma(d)\Gamma(k+1)\Gamma(a-b-d+\half)\Gamma(2a-b+2k+1)\Gamma(a-d+k+1)},
\]
obtained from Dougall's ${}_5F_4$ summation by the substitution $b\to b/2$, $c\to b/2+\half$. Our term $F$
has the same shift quotients in $n$ and in $j$ as
\[
\textsf{Seed3}\bigl(\half-t,\ -n,\ -n-t,\ n+j+\half\bigr):
\]
indeed $a+2k=f(n,j;t)$, and comparing the gamma factors one by one reproduces \eqref{eq:rn} and \eqref{eq:rj}.
(Because $1/\Gamma(b)$ vanishes at $b=-n$, the specialization has to be read at the level of shift quotients;
the finite products defining $L$ give a normalization that avoids this.) In Au's terminology this is the WZ
pair attached to the seed with shifts $(0,-1,-1;+1)$ in $(a,b,d;k)$. We have not found this specialization, or
identity \eqref{eq:param}, in \cite{AuHarm}, and we did not find the series $\sum(21k-8)w_k$ there; we have
not searched \cite{AuJSC} beyond its list of seeds as quoted in \cite{AuHarm}.

\section{How this paper was produced}\label{sec:ai}

Nothing in this section is needed for the proof, but the reader is entitled to know it.

\AuthorBackground\ The proof in this paper was not found by the author. It was found by an AI system and
checked by AI systems, under the author's direction, in the following way.

\begin{enumerate}
\item \emph{Choice of problem.} The target was chosen by the author, with the help of an AI assistant
(Anthropic's Claude, used through the Claude Code application), from the list of open conjectures in
\cite{Sun}. The assistant first confirmed \eqref{eq:main} numerically to $106$ digits.
\item \emph{Discovery.} On 30 November 2026 a task description written by the assistant (stating the
conjecture, the known relatives \eqref{eq:zeil} and Au's companion, and the heuristic that $H_{3k-1}$ should
come from differentiating a parametric WZ pair) was given to OpenAI's model \texttt{gpt-6.2-astra}, run through
the Codex command-line tool (version 0.172.0, highest reasoning setting, web search enabled). In a single
unattended run of about $26$ minutes the model returned the WZ pair of Section~2, identified it with Au's
\textsf{Seed3}, and gave a proof sketch with its own exact-arithmetic checks.
\item \emph{Independent verification.} Claude (model \texttt{claude-fable-5-2}) then checked the argument
without using the first model's code: it wrote its own exact polynomial arithmetic to verify
\eqref{eq:wzrat}, verified the remaining identities exactly, re-derived every analytic step, and replaced
every unspecified constant by an explicit one. The text of Sections~2--10 and Appendix~\ref{app:code} was
written by Claude on that basis.
\item \emph{Adversarial reading.} A fresh session of \texttt{gpt-6.2-astra}, given only the expanded text and
instructed to find an error, re-derived all steps with new code of its own and reported no error and one
notational omission (now corrected). Note that this is the same model that found the proof.
\item \emph{Literature search.} On 30 November 2026 Claude searched for an existing proof: the MathOverflow
question \cite{SunMO} (no answers), the versions of \cite{Sun} (latest: v3, 13 April 2026), the papers citing
\cite{Sun} known to Semantic Scholar, arXiv listings for 2026 by author and by subject, and \cite{AuHarm}.
None was found. The search was limited to titles, abstracts and the full texts of the citing papers, so we
cannot exclude that a proof exists elsewhere.
\end{enumerate}

The author directed the work, decided what to do at each stage, and is responsible for this submission. The
author has not verified the proof line by line independently of the AI systems, and at the time of writing
\textbf{no human mathematician has checked it}. The verification scripts are included with this
submission as ancillary files, and the prompts given to the models, together with the models' own write-ups, are
included as AI provenance files.

\appendix
\section{Exact check of the WZ identity}\label{app:code}

The following Python~3 program (standard library only) expands the cross-multiplied numerator of
\eqref{eq:wzrat} with exact rational coefficients and confirms that it vanishes identically.

{\scriptsize
\begin{verbatim}
from fractions import Fraction as Fr

class Pol:                                   # polynomials in (n, j, t) over Q
    def __init__(s, c): s.c = {k: v for k, v in c.items() if v}
    def __add__(s, o):
        o = lift(o); c = dict(s.c)
        for k, v in o.c.items(): c[k] = c.get(k, 0) + v
        return Pol(c)
    __radd__ = __add__
    def __neg__(s): return Pol({k: -v for k, v in s.c.items()})
    def __sub__(s, o): return s + (-lift(o))
    def __rsub__(s, o): return lift(o) - s
    def __mul__(s, o):
        o = lift(o); c = {}
        for (a, b, d), v in s.c.items():
            for (x, y, z), w in o.c.items():
                k = (a + x, b + y, d + z); c[k] = c.get(k, 0) + v * w
        return Pol(c)
    __rmul__ = __mul__

def lift(x): return x if isinstance(x, Pol) else Pol({(0, 0, 0): Fr(x)})

n, j, t = Pol({(1, 0, 0): Fr(1)}), Pol({(0, 1, 0): Fr(1)}), Pol({(0, 0, 1): Fr(1)})
h = Fr(1, 2)

def f(n, j): return 2*n + 2*j + 3*h - t
# B = f + Pnum*Qnum / (Pden*Qden)
def Pnum(n, j): return (n + j + 1 - t) * (n + 2*j + 1)
def Pden(n, j): return (2*n + 1) * (3*n + 2*j + 3 - 2*t)
def Qnum(n, j): return (j + h - t) * 8 * (2*n + j + 2) - (n + 1 - t) * (3*n + 2)
def Qden(n, j): return 8 * (2*n + j + 2)

d = 3*n + 2*j + 3 - 2*t
Rn_num = (n+1-t)*(n+1+t)*(n+1)*(3*n+2)*(3*n+3)*(3*n+4)*(n+j+1-t)*(n+2*j+1)
Rn_den = 4*(n+j+3*h)*(2*n+1)*(2*n+2)*d*(d+1)*(d+2)*(2*n+j+2)*(2*n+j+3)
Rj_num = (n+j+1-t)*(n+2*j+1)*(n+2*j+2)*(j+h-t)
Rj_den = (n+j+3*h)*d*(d+1)*(2*n+j+2)

# cross-multiplied numerator of LHS - RHS (the f(n,j) terms cancel):
#   Rn_num/Rn_den * f(n+1,j) - Rj_num/Rj_den * (f(n,j+1) + PQ(n,j+1)) + PQ(n,j)
D0 = Pden(n, j) * Qden(n, j)
D1 = Pden(n, j + 1) * Qden(n, j + 1)
num = (Rn_num * f(n + 1, j) * Rj_den * D1 * D0
       - Rj_num * (f(n, j + 1) * D1 + Pnum(n, j + 1) * Qnum(n, j + 1)) * Rn_den * D0
       + Pnum(n, j) * Qnum(n, j) * Rn_den * Rj_den * D1)
print("nonzero coefficients of the numerator:", len(num.c))
assert not num.c
\end{verbatim}
}

\end{document}